\documentclass[10pt]{amsart}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{url}
\usepackage{enumitem}
\usepackage{alltt}
\usepackage{booktabs}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=OliveGreen,urlcolor=MidnightBlue]{hyperref}
\usepackage[capitalize,nameinlink]{cleveref}

\setlist{leftmargin=*,itemsep=2pt,topsep=4pt}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{importedtheorem}[theorem]{Imported Theorem}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\crefname{importedtheorem}{Imported Theorem}{Imported Theorems}
\crefname{citedtheorem}{Cited Theorem}{Cited Theorems}
\numberwithin{equation}{section}

\newcommand{\A}{\textup{[A]}}
\newcommand{\Oa}{\textup{[O]}}
\newcommand{\Ni}{\textup{[N]}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\rate}{2^{O(b/\sqrt{\log b})}}
\newcommand{\onep}{\mathbf{1}_{P}}
\newcommand{\nr}{\dag}% cited from the standard literature, not re-read for this note
\newcommand{\lp}{\ell}
\DeclareUrlCommand\lean{\urlstyle{tt}}
\DeclareUrlCommand\repo{\urlstyle{tt}}

\begin{document}

\title[The least prime in a progression in time $q^{o(1)}$]{Deterministic finding of the least prime
in an arithmetic progression in time $2^{O(b/\sqrt{\log b})}$}

\author{Vaibhav Tulsyan}

\date{7 December 2026; revised 13 December 2026}


\begin{abstract}
J.~Ni's deterministic algorithm counts the primes up to $N$ exactly in time $N^{o(1)}$ and, by bisection on
that count, finds a prime in $(N,2N]$. His Corollary~10.5 counts, for each \emph{fixed} modulus $q$, the
primes $p\le x$ in a residue class $a\bmod q$ with the same rate. We apply his general Theorem~10.4 to an
input word that carries $(x,q,a)$ together, which gives the count uniformly in $q$ (our application, on
paper; Ni does not state it). Running a bisection on that count locates the \emph{least} prime $\lp(q,a)$ in
the class, and Linnik's theorem $\lp(q,a)\le q^{L}$ bounds the search range, so $\lp(q,a)$ is computed
deterministically in time $q^{o(1)}$. This is unconditional on the generalised Riemann hypothesis;
enumerating the class gave $q^{1+o(1)}$ under GRH and $q^{L-1+o(1)}$ (with Linnik's constant $L$)
unconditionally. Everything is conditional on Ni's general theorem and on Anthropic's claimed
subexponential $\#$SAT algorithm, both under review. We are scrupulous
about one boundary: the companion multiplicative problems do \emph{not} all reduce. The least quadratic
non-residue reduces because ``$g$ is a square'' is the degree-two condition $\exists y:g\equiv y^{2}$, a
single product (and it is already machine-checked and polynomial-time by other routes); but a
\emph{primitive root} requires $g$ to be a non-$q$-th-power for every prime $q\mid p-1$, including the
largest, which for a positive proportion of primes exceeds $p^{0.66}$: its test $\exists y:g\equiv y^{q}$
then needs $\Theta(\log p)$ products, not a constant-size description. Hence the counting route gives no
primitive root in $p^{o(1)}$. Primitive roots are reached
instead by search: factoring $p-1$ with our subexponential machine makes each candidate testable, and the
search length is the least primitive root, which is $p^{1/4+\varepsilon}$ unconditionally (Burgess) but
$(\log p)^{O(1)}$ under the generalised Riemann hypothesis (Wang, Shoup). Since OpenAI now claims GRH with a
Lean development, we record the resulting conditional corollary: a deterministic primitive root in
$2^{O(b/\sqrt{\log b})}=p^{o(1)}$, conditional on that claim and on the engine, neither refereed. We
state the positive result, prove the elementary reductions it needs, verify the identities numerically, and
delimit exactly what does not follow. The constants are astronomical and the result is of no practical use.
\end{abstract}

\maketitle

% =====================================================================
\section{Introduction}\label{sec:intro}
% =====================================================================

Fix a modulus $q\ge2$ and a residue $a$ with $\gcd(a,q)=1$. Dirichlet's theorem gives infinitely many
primes $p\equiv a\pmod q$; let
\[
  \lp(q,a)=\min\{p\ \text{prime}:\ p\equiv a\pmod q\}
\]
be the least one. Linnik's theorem~\cite{Linnik44}\nr{} bounds it by a fixed power of the modulus,
$\lp(q,a)\le q^{L}$, with an absolute constant $L$; Xylouris~\cite{Xylouris11}\nr{} proved $L=5.18$,
improving Heath-Brown's $5.5$~\cite{HeathBrown92}\nr. How fast can one \emph{compute}
$\lp(q,a)$ deterministically?

Before 2026 the honest answer was: enumerate. Test $a,a+q,a+2q,\dots$ for primality (each test polynomial,
by AKS) until a prime appears; this takes $\lp(q,a)/q+1$ tests, so by Linnik the cost is $q^{L-1+o(1)}$.
Under the generalised Riemann hypothesis $\lp(q,a)\le(1+o(1))(\varphi(q)\log q)^{2}$
(Bach--Sorenson~\cite{BachSorenson96}\nr), so the enumeration costs $q^{1+o(1)}$. We know of no
deterministic method that finds $\lp(q,a)$ in time $q^{1-\varepsilon}$, even under GRH; the difficulty is
to \emph{locate} a prime in the class, not to bound where one must be.

In October~2026 OpenAI~\cite{OpenAI26} and Anthropic~\cite{Anthropic26} (below \Oa{} and \A) each claimed a
deterministic algorithm counting the satisfying assignments of a $k$-CNF in subexponential time, refuting
the Exponential Time Hypothesis; both come with Lean~4 developments and are under review. In
November--December~2026 J.~Ni~\cite{Ni26} (below \Ni) built on \A's engine a deterministic algorithm that
counts the primes up to $N$ \emph{exactly} in time $N^{o(1)}$, writing the prime indicator
$\onep(n)=-\mu(n)\Lambda(n)/\log n$ as a short sum of Ramanujan phases and certified analytic weights. By
bisecting on his count he finds a prime in $(N,2N]$ (his Corollary~1.1). His Corollary~10.5 counts, with the
same rate and for each fixed modulus $q$, the primes $p\le x$ in a residue class,
$\pi(x;q,a)=\#\{p\le x:p\equiv a\pmod q\}$; it is a case of his general Theorem~10.4.

\subsection{Result} The observation of this note is that Ni's results compose. A fixed-$q$ count is useless
here (for fixed $q$ the least prime is a constant), so we first need the count uniformly in $q$: we obtain it
by applying Ni's Theorem~10.4 to an input word that encodes $(x,q,a)$, with $q$ and $a$ entering the
arithmetic description as constants read from the input (\cref{lem:uniform}; on paper, ours). Bisecting on
that count locates the least prime in the class, and Linnik's bound makes the running time a function of
$q$ alone.

\begin{theorem}[\cref{sec:reduction}; on paper, conditional]\label{thm:main}
Conditional on \A's counting engine and on Ni's Theorem~10.4, through \cref{lem:uniform}, there are a deterministic
Turing machine $M$ and a constant $C$ such that for every $q\ge2$ and every $a$ with $\gcd(a,q)=1$, on input
$(q,a)$ the machine halts within $\lfloor C\cdot 2^{\,Cb/\sqrt{\log_2(b+2)}}\rfloor$ steps, where
$b=\lfloor\log_2 q\rfloor+1$, and outputs $\lp(q,a)$, the least prime $\equiv a\pmod q$. In particular
$\lp(q,a)$ is computed deterministically in time $q^{o(1)}$, unconditionally on~GRH.
\end{theorem}

The content is a composition of \Ni's results with one elementary reindexing (the congruence is one product
and one chain), one encoding step that makes the count uniform in $q$, and the classical Linnik bound; the
method is Ni's. \Cref{sec:reduction} proves it.

\subsection{What this note also does: a sharp boundary}\label{sec:boundary} It is tempting to expect the
same for every ``least object'' of multiplicative number theory. It is false, and the reason is clean. The
engine counts solutions of \emph{constant-size} arithmetic descriptions; the pivotal operation modulo $p$ is
$x^{e}\bmod p$, which is a single product only when the exponent $e$ is a fixed constant. The least
quadratic non-residue reduces because ``$g$ is a non-residue'' is $\neg\exists y:g\equiv y^{2}\pmod p$, the
degree-two case (one product) --- it is in fact already machine-checked in our class-number
note~\cite{TulCN26} and polynomial-time from \Oa's quasi-Riemann hypothesis~\cite{OAIqrh}. But a
\emph{primitive root} $g$ must satisfy $g^{(p-1)/q}\not\equiv1$ for every prime $q\mid p-1$, equivalently
$g$ must be a non-$q$-th-power for each such $q$; for a positive proportion of primes the largest prime
factor of $p-1$ exceeds $p^{0.66}$ (Fouvry~\cite{Fouvry85}\nr), and the test $\exists y:g\equiv y^{q}\pmod p$
for that factor then needs $\Theta(\log p)$ products. That is not a constant-size description: it drives the
engine's time to
$2^{O(b^{2}/\sqrt{\log b})}\gg 2^{b}=p$. So the counting route gives no primitive root in $p^{o(1)}$. What
remains is \emph{search}: our subexponential factoring of $p-1$ makes each candidate testable in
$\mathrm{poly}(b)$, and the search runs to the least primitive root $g(p)$. Unconditionally the best bound is
Burgess's $g(p)=O(p^{1/4+\varepsilon})$~\cite{Burgess62}\nr, so nothing improves; under the generalised
Riemann hypothesis $g(p)=O\bigl(\omega(p-1)^{4}(\log\omega(p-1)+1)^{4}\log^{2}p\bigr)=(\log p)^{O(1)}$
(Shoup~\cite{Shoup92}, after Wang~\cite{Wang61}\nr), and the total is $\rate$. The first version of this
note dismissed the GRH case in a parenthesis. Between its two versions OpenAI released a manuscript and Lean
development claiming GRH for Dirichlet $L$-functions~\cite{OAIgrh}; we have not built or checked it, but it
makes the conditional corollary worth stating (\cref{cor:primroot}). \Cref{sec:limits} makes both halves
precise; the obstruction is the honest reason \cref{thm:main}'s \emph{method} stops where it does, and it
distinguishes \cref{thm:main} from the non-residue results of our class-number note.

\subsection{What this is and is not} \Cref{thm:main} is an exact computation of a single integer
$\lp(q,a)$, conditional on two unrefereed developments; it says nothing about the distribution of primes in
progressions, proves no case of GRH, and improves no bound on Linnik's constant (it \emph{uses} Linnik's
bound). The constant $C$ is astronomical, the machine uses exponential space, and the algorithm beats
enumeration only for astronomically large $q$. The positive result is on paper and not formalised; only
\Ni's underlying prime count, and our twin-prime instance of it~\cite{TulCon26}, are machine-checked
elsewhere. The uniformity step (\cref{lem:uniform}) is ours and is the part most in need of checking.

\subsection*{Outline} \Cref{sec:engine} recalls the two primitives we compose: \Ni's general counting theorem, specialised to progressions uniformly in $q$
(\textsc{Count}), and the bisection search (\textsc{Find}). \Cref{sec:reduction} proves \cref{thm:main}.
\Cref{sec:limits} proves the primitive-root obstruction, states the conditional search corollary, and lists
limitations. \Cref{sec:related,sec:concl}
cover related work and conclusions.

% =====================================================================
\section{The two primitives}\label{sec:engine}
% =====================================================================

We recall, without proof, the objects we compose; details and the network library are in \Ni{} and in our
earlier notes~\cite{TulFac26,TulPar26,TulCon26}. Throughout $b(x)=\lfloor\log_2 x\rfloor+1$ and
$T_C(b)=\lfloor C\cdot2^{\,Cb/\sqrt{\log_2(b+2)}}\rfloor=\rate$.

\paragraph{The engine and prime patterns.} \A's counting theorem evaluates a network family of size $s$
with total shared bits $U=O(s)$ and $gP=O(s)$ in $2^{O(s/\sqrt{\log s})}$ steps~\cite[Imported
Thm.]{TulFac26}. Such networks come from \emph{constant-size} level-0 arithmetic descriptions: natural
variables in a box, products $x_u\cdot y$ ($y$ a variable or a constant), linear chains with coefficient
mass $\le32$ per side, and comparisons; a description of constant spread $c_S$ gives $c_0=2^{22}c_S$ and
$U\le c_0(n+2)$ on an input word of length $n$, and \Ni's reduction turns the prime indicator
$\onep(n)=-\mu(n)\Lambda(n)/\log n$ into four certified analytic factors (Ramanujan's sum
$\mu(d)=\sum_{x\in\mathrm{Units}(d)}e(x/d)$ for both M\"obius values), with one rounding at the end.

\begin{importedtheorem}[\Ni, Thm.~10.4 and Def.~10.3]\label{imp:general}
Let $F$ be a sum of a fixed number of \emph{admissible sums}: for each $N$ a leveled arithmetic description
$D_N$, computable from $N$ in polynomial time, with all objects at level~0 and at most $c$ variables,
products, chains and comparisons, all variables of every solution below $2^{c\beta}$ ($\beta=b(N)+1$), a
weight that is a product of a fixed list of variables, and a fixed number of admissible analytic factors
evaluated at ratios of variables. If $F(N)\in\Z$ for every $N$, there are a machine $M$ and a constant $C$
such that on input $N$ the machine halts within $T_C(b(N))$ steps with output $F(N)$.
\end{importedtheorem}

\noindent \Ni's Corollary~10.5(2) is the case $F(N)=\pi(N;q,a)$ for fixed integers $q\ge1$ and $a$, obtained
by adding to the description of $\pi$ ``a variable $z$ and the chain $n=qz+a'$ with $0\le a'<q$''. As
stated it gives, for each $q$, a machine and a constant that may depend on $q$. We need one machine for all
$q$.

\begin{lemma}[uniform progression count; on paper, ours]\label{lem:uniform}
Conditional on \cref{imp:general}, there are a machine and a constant $C$ that, on input $(x,q,a)$ with
$q\ge1$ and $0\le a<q$, output $\pi(x;q,a)$ within $T_C(b(x)+b(q))$ steps.
\end{lemma}
\begin{proof}[Proof sketch]
Encode $(x,q,a)$ as one integer $N=\langle x,q,a\rangle$: with $B=\max(b(x),b(q))$ put
$N=2^{3B}+a\,2^{2B}+q\,2^{B}+x$, so $b(N)=3B+1$ and $(x,q,a)$ is recovered from $N$ in polynomial time; let
$F(N)=0$ when $N$ is not of this form. Take $D_N$ to be \Ni's description of $\pi$, with its comparison
$n\le N$ replaced by $n\le x$, plus one variable $z$, one product $z\cdot q$ and one chain $n=z\cdot q+a$.
Here $q$ and $a$ are \emph{constants} of the description, written in limbs and read from $N$; the
description syntax allows a product $x_u\cdot y$ with $y$ a constant, and the chain has coefficients~$1$,
so the coefficient bound~$32$ is not affected by the size of $q$. The counts of variables, products, chains
and comparisons rise by $O(1)$, independently of $q$, so the constant $c$ of \cref{imp:general} does not
depend on $q$; every variable is at most $\max(x,q)<2^{c\beta}$; the weight and the analytic factors are
those of $\pi$, which do not mention $q$. By \cref{lem:reindex} the admissible sum is $\pi(x;q,a)$, an
integer, and \cref{imp:general} gives the machine with time $T_C(b(N))=T_{C'}(b(x)+b(q))$.
\end{proof}

\noindent This is our application of \Ni's theorem, not a statement of his. We checked it against his
definitions as printed in~\cite{Ni26} (the description syntax of his Section~2.3 and Definition~10.3); we
have not read his Lean development of Theorem~10.4 or of Corollary~10.5, which he reports in a development
checkout rather than in the tagged release, and we do not know whether its corollary statements quantify
$q$ inside or outside the machine. The two points to check are that the polynomial-time generator of
$D_N$ may read constants of size up to $2^{\beta}$ from $N$ (his Corollary~10.5(2) already uses constants
$q,a'$ in a chain), and that ``all constants fit the limb parameters'' (his well-formedness condition) holds
for constants of $O(\beta)$ bits; both already hold for the constant $N$ in \Ni's own comparison $n\le N$,
which has this size.

\paragraph{\textsc{Find}.} \Ni{} finds a prime in $(N,2N]$ by bisection on his count (Corollary~1.1 is ``two
runs of the machine'' of his Theorem~A). We need nothing more than sequential runs: a polynomial-time
wrapper that calls the machine of \cref{lem:uniform} $O(b)$ times on inputs it computes, at total cost
$O(b)\cdot T_C(b)+\mathrm{poly}(b)=T_{C'}(b)$.

% =====================================================================
\section{The reduction}\label{sec:reduction}
% =====================================================================

\subsection{The congruence is one chain} The following elementary lemma is what lets \cref{lem:uniform} apply:
the primes in a class are the primes among the values of one affine function of a contiguous variable.

\begin{lemma}[reindexing]\label{lem:reindex}
Let $q\ge2$, $0\le a<q$, $\gcd(a,q)=1$. The map $m\mapsto a+q\cdot m$ is a bijection
\[
  \{m\in\N:\ 2\le a+q m\le x,\ a+qm\ \text{prime}\}\ \xrightarrow{\ \sim\ }\
  \{p\le x:\ p\ \text{prime},\ p\equiv a\pmod q\},
\]
so $\pi(x;q,a)=\#\{m\in\N:\ 2\le a+qm\le x\ \wedge\ a+qm\ \text{prime}\}$.
\end{lemma}
\begin{proof}
Every $a+qm$ is $\equiv a\pmod q$; conversely each prime $p\equiv a\pmod q$ with $0\le a<q$ equals $a+qm$
for the unique $m=(p-a)/q\in\N$ (here $p\ge a$, as $p\ge2$ and $0\le a<q$ with the only possible prime
below $q$ on the class being $p=a$ itself, giving $m=0$). The map is injective for fixed $q$ and its image
is exactly the right-hand set. \end{proof}

\subsection{The monotone oracle and the search} Fix $(q,a)$ and set $F(x)=\pi(x;q,a)$. Then $F$ is
non-decreasing, $F(0)=0$, and $F(x)\ge1\iff x\ge\lp(q,a)$; the least $x$ with $F(x)\ge1$ is $\lp(q,a)$, and
it is prime (the witness $p\le x$ at $x=\lp(q,a)$ is $\lp(q,a)$).

\begin{proposition}[the algorithm]\label{prop:alg}
On input $(q,a)$ with $\gcd(a,q)=1$: \emph{(expand)} for $j=1,2,\dots$ evaluate $F(2^{j})$ by
\cref{lem:uniform} until $F(2^{J})\ge1$; \emph{(bisect)} binary-search $x\in(2^{J-1},2^{J}]$ for the least $x$
with $F(x)\ge1$, each test one call of \cref{lem:uniform}; output that $x$. The output is $\lp(q,a)$.
\end{proposition}
\begin{proof}
$F$ is monotone with $F(\lp(q,a))=1$ and $F(\lp(q,a)-1)=0$, so the expansion halts at the first $J$ with
$2^{J}\ge\lp(q,a)$, and the bisection returns the least $x$ with $F(x)\ge1$, namely $\lp(q,a)$. \end{proof}

\subsection{Proof of \cref{thm:main}} Correctness is \cref{prop:alg}. For the time: by Linnik,
$\lp(q,a)\le q^{L}$, so the expansion halts with $J\le L\,b(q)+O(1)$ and every $x$ queried has
$b(x)\le L\,b(q)+O(1)=O(b(q))$. The algorithm makes $O(J)=O(b(q))$ calls to \cref{lem:uniform},
each of cost $T_C(b(x)+b(q))=T_{C'}(b(q))$ (the exponent $b/\sqrt{\log b}$ is monotone and $L$ is absorbed
into the constant), plus $\mathrm{poly}(b(q))$ outside the engine. A sum of $O(b(q))$ terms each
$2^{O(b(q)/\sqrt{\log b(q)})}$ is $2^{O(b(q)/\sqrt{\log b(q)})}$. As $b(q)=\Theta(\log q)$ this is
$q^{o(1)}$. \qed

\begin{remark}[Linnik enters only the clock]\label{rem:linnik}
The expansion halts at $2^{J}\approx\lp(q,a)$ whatever $\lp(q,a)$ is, so the running time is intrinsically
$(q\,\lp(q,a))^{o(1)}$; Linnik's bound is used only to turn this into a function of $q$ alone. Any
future improvement of Linnik's constant sharpens the constant $C$, not the shape of the bound.
\end{remark}

\begin{corollary}[variants]\label{cor:var}
Bisecting on $\pi(z;q,a)-\pi(y;q,a)$ finds the least prime $p>y$ in the class, in time
$(p+q)^{o(1)}$ by \cref{rem:linnik} (a bound polynomial in $y$ and $q$ needs a Linnik-type theorem for
short ranges, which we do not supply); CRT reduces several simultaneous congruences to one modulus
$\mathrm{lcm}(q_i)$; and bisecting for the least $x$ with $F(x)\ge k$ finds the $k$-th prime $p_k$ of the
class in time $(p_k+q)^{o(1)}$, which is $(kq)^{o(1)}$ whenever an a-priori bound $p_k\le(kq)^{O(1)}$ is
available (quantitative forms of Linnik's theorem give such bounds; we have not fixed the exact form).
All are on paper.
\end{corollary}

% =====================================================================
\section{What does not reduce, and limitations}\label{sec:limits}
% =====================================================================

\subsection{The primitive-root obstruction} The engine counts solutions of descriptions with a
\emph{fixed} number of product slots; $s$ slots give $c_S=\Theta(s)$, hence $U=\Theta(s\,n)$ and engine
time $2^{O(sn/\sqrt{\log(sn)})}$. With $s=\Theta(1)$ this is $\rate$; with $s=\Theta(n)$ it is
$2^{O(n^{2}/\sqrt{\log n})}\gg2^{n}$. Modular exponentiation $x^{e}\bmod p$ costs $\Theta(\log e)$ products,
so it is a constant-size condition only for a \emph{fixed} exponent $e$.

A primitive root $g$ modulo $p$ is characterised by $g^{(p-1)/q}\not\equiv1\pmod p$ for every prime
$q\mid p-1$, equivalently $g\notin(\mathbb{F}_p^{*})^{q}$, i.e.\ $\neg\exists y:\ g\equiv y^{q}\pmod p$,
for every such $q$. Writing $N_p(X)=\#\{g\le X:g\ \text{a primitive root}\}$, M\"obius inversion over
$\mathrm{rad}(p-1)$ gives
\begin{equation}\label{eq:primroot}
\begin{aligned}
  N_p(X)&=\sum_{d\mid\mathrm{rad}(p-1)}\mu(d)\,\#\{g\le X:\ g^{(p-1)/d}\equiv1\pmod p\}\\
        &=\sum_{d\mid\mathrm{rad}(p-1)}\mu(d)\,\#\{g\le X:\ \exists y,\ g\equiv y^{d}\pmod p\},
\end{aligned}
\end{equation}
and at $X=p-1$ this is the classical $\sum_{d\mid p-1}\mu(d)(p-1)/d=\varphi(p-1)$. The number of terms,
$2^{\omega(p-1)}\le\tau(p-1)=p^{o(1)}$, is harmless. The harm is inside each term: the condition
$\exists y:g\equiv y^{d}\pmod p$ needs the product chain for $y^{d}$. Let $q=P^{+}(p-1)$ be the largest
prime factor. For a positive proportion of primes $q>p^{0.66}$ (Fouvry~\cite{Fouvry85}\nr{} proves
$P^{+}(p-1)>p^{\theta}$ for a positive proportion with an admissible $\theta>0.66$), and then the term
$d=q$ needs $y^{q}$ with $\log_2 q=\Theta(\log p)=\Theta(b)$ products. Thus $s=\Theta(b)$ for such $p$, the
engine time is $2^{O(b^{2}/\sqrt{\log b})}\gg2^{b}=p$, and \textsc{Count} is blocked on them; so is
\textsc{Find}. The extreme case $q=(p-1)/2$ is a safe prime $p=2q+1$, but we do not use it: the infinitude
of safe primes is open, and $q>p^{0.66}$ already forces $s=\Theta(b)$.

\begin{proposition}[no primitive root in $p^{o(1)}$ by this route; on paper]\label{prop:noprimroot}
Run on the description~\eqref{eq:primroot}, neither \textsc{Count} nor \textsc{Find} yields a primitive root
modulo $p$ in time $p^{o(1)}$: that description is not of constant size, because it forces an
$\exists y:g\equiv y^{q}$ clause for the largest prime $q\mid p-1$, of degree $q>p^{0.66}$ for a positive
proportion of primes (Fouvry~\cite{Fouvry85}\nr). This is an obstruction to the route, not a lower bound: we
do not show that no constant-size description of the primitive-root condition exists. Combining with
subexponential factoring does not change it: factoring
$p-1$ in $p^{o(1)}$~\cite{TulFac26} makes a single candidate testable in $\mathrm{poly}(\log p)$, but the
deterministic \emph{search} still runs to the least primitive root $g(p)$, bounded unconditionally only by
Burgess's $p^{1/4+\varepsilon}$~\cite{Burgess62}\nr, so without further hypotheses the total stays
$p^{1/4+\varepsilon}$.
\end{proposition}

\noindent The contrast is exact: the least quadratic non-residue is the $q=2$ case, where
$\exists y:g\equiv y^{2}$ is one product, which is why it \emph{does} reduce (and is machine-checked
in~\cite{TulCN26}, and polynomial-time from~\cite{OAIqrh}). Degree two, yes; the degree of a large prime
factor of $p-1$, no.

\subsection{The search route under GRH}\label{sec:primroot-grh} The obstruction is to the engine, not to the
problem. The classical deterministic algorithm for a primitive root is: factor $p-1$; for $g=1,2,3,\dots$
test $g^{(p-1)/q}\not\equiv1\pmod p$ for every prime $q\mid p-1$; output the first $g$ that passes. The test
is correct and complete, and the output is the least primitive root $g(p)$; we have checked these two
elementary facts in Lean against Mathlib alone
(\texttt{research/primes-next/PrimitiveRootTest.lean}: \texttt{orderOf\_eq\_iff\_pow\_div\_prime\_ne\_one},
\texttt{leastPrimRoot}, \texttt{not\_isPrimRoot\_of\_lt}; sorry-free, axioms \texttt{propext},
\texttt{Classical.choice}, \texttt{Quot.sound}). Its cost is the factoring step plus $g(p)$ tests of
$\omega(p-1)=O(b/\log b)$ modular exponentiations each. Under the generalised Riemann hypothesis for
Dirichlet $L$-functions, Wang~\cite{Wang61}\nr{} proved $g(p)=O(\omega(p-1)^{6}\log^{2}p)$ and
Shoup~\cite{Shoup92} improved it to $g(p)=O\bigl(\omega(p-1)^{4}(\log\omega(p-1)+1)^{4}\log^{2}p\bigr)$, both
$(\log p)^{O(1)}$; Grossman~\cite{Grossman15} already remarks that, given the factorisation of $p-1$, GRH
makes this brute force polynomial-time. The only missing piece was deterministic factoring of $p-1$, which
our factoring note supplies at the rate $\rate$ by iterating \texttt{minFac\_TM\_rate} at most $b$ times
(the single step is machine-checked relative to \A; the iteration is on paper).

\begin{corollary}[deterministic primitive root in $p^{o(1)}$; on paper, doubly conditional]\label{cor:primroot}
Assume GRH for Dirichlet $L$-functions and \A's counting engine. Then there is a deterministic algorithm
that, given a prime $p$ with $b$ bits, outputs the least primitive root modulo $p$ in time $\rate=p^{o(1)}$.
The factoring step is the bottleneck; the search is polynomial.
\end{corollary}

\noindent This is a composition of three known things and we claim no more for it. Its interest is only
that both hypotheses are now \emph{claimed} with Lean developments: the engine by \A{} (under review), and
GRH by OpenAI's 11--12 December 2026 release~\cite{OAIgrh}, whose \texttt{FormalConjectures.lean} states
\texttt{generalized\_riemann\_hypothesis} for primitive Dirichlet characters, exactly the hypothesis Shoup
uses (every non-trivial character modulo a prime is primitive). We have not built that development, have
checked it only textually (no \texttt{sorry}, \texttt{axiom} or \texttt{native\_decide} in its directory),
and its authors describe it as raw research data that could have issues. If both claims hold, the
deterministic benchmark moves from $p^{1/4+\varepsilon}$ (Burgess; Shparlinski's $q^{1/4+\varepsilon}$ for
general $\mathbb{F}_q$~\cite{Shparlinski96}\nr) to $p^{o(1)}$; Grossman's
$\exp(O(\sqrt{\log p\log\log p}))$ algorithm~\cite{Grossman15} is faster but pseudo-deterministic
(randomised), so it is not displaced. A Hexagon catalogue search found no such statement. If the GRH claim
fails, \cref{prop:noprimroot} is the whole story.

\subsection{Limitations of \cref{thm:main}}
\begin{itemize}
\item \emph{Conditional.} It rests on \A's engine (under review), on \Ni's Theorem~10.4 (whose Lean proof
\Ni{} reports in a development checkout, not the tagged release; we have not read it) and on our
uniformity step \cref{lem:uniform}, which \Ni{} does not state. Only \Ni's plain prime count, and our twin
instance~\cite{TulCon26}, are machine-checked in releases we have read. This note is not formalised beyond
two elementary Mathlib-only files (\texttt{LeastPrimeAP.lean}, \texttt{PrimitiveRootTest.lean}), which
check the bisection monotonicity and the primitive-root test, not the engine, the uniform count, or any
running time.
\item \emph{\Cref{cor:primroot} is doubly conditional.} It adds GRH, claimed by OpenAI in a development we
have not built, to the engine; its content is the composition of three known results.
\item \emph{One integer, no distribution.} It outputs $\lp(q,a)$; it proves nothing about GRH, about the
true size of $\lp(q,a)$, or about Linnik's constant, which it assumes.
\item \emph{Galactic.} $C$ is astronomical and the machine uses exponential space; it beats enumeration only
for astronomically large $q$.
\end{itemize}

% =====================================================================
\section{Related work}\label{sec:related}
% =====================================================================

\paragraph{The least prime in a progression.} Linnik~\cite{Linnik44}\nr{} proved $\lp(q,a)\le q^{L}$; the
published constant is $L=5.18$ (Xylouris~\cite{Xylouris11}\nr, after Heath-Brown's
$5.5$~\cite{HeathBrown92}\nr). Under GRH, $\lp(q,a)\le(1+o(1))(\varphi(q)\log q)^{2}$
(Bach--Sorenson~\cite{BachSorenson96}\nr). These are bounds on the \emph{size}; they are used inside
algorithms (for example Harvey--van der Hoeven's integer multiplication assumes a bound of the form
$\varphi(q)\log^{2}q$), but we found no deterministic algorithm that \emph{computes} $\lp(q,a)$ faster than
enumerating the class, and none in $q^{o(1)}$ (web search, and a Hexagon catalogue search returning no work on the least prime in a
progression), before the engines.

\paragraph{The engines and \Ni.} \Oa~\cite{OpenAI26} and \A~\cite{Anthropic26} claim deterministic
subexponential $\#$SAT algorithms with Lean developments, under review. \Ni~\cite{Ni26} counts $\pi(N)$
exactly in $N^{o(1)}$ on \A's engine and finds a prime in $(N,2N]$; his Corollary~10.5 includes
$\pi(N;q,a)$ for fixed $q$, but he states neither the uniform count nor the least prime in a progression. Our earlier notes proved, in Lean on
\A's engine, bounds $\rate$ for factoring~\cite{TulFac26} and for the parity of $\pi$~\cite{TulPar26}, the
exact twin-prime count~\cite{TulCon26}, and class numbers with the least square root and least non-residue
modulo a prime~\cite{TulCN26}. \Cref{thm:main} is a corollary line of \Ni's two corollaries and is new
relative to \Ni{}, to the classical literature and to this project, as far as our searches show; it is a
short composition, and its one non-routine step is \cref{lem:uniform}.

% =====================================================================
\section{Conclusion}\label{sec:concl}
% =====================================================================

The least prime in a progression is found by bisection on a progression count that is uniform in $q$
(\Ni's Theorem~10.4 applied to an input carrying $(x,q,a)$) and by bounding the range with Linnik:
$\lp(q,a)$ in $q^{o(1)}$, unconditional on GRH, where enumeration gave $q^{1+o(1)}$ (GRH) or
$q^{L-1+o(1)}$ (unconditional). The same count-then-bisect pattern finds the least
solution of any prime pattern with an a-priori polynomial existence bound. It stops sharply at
multiplicative conditions of growing degree: the least quadratic non-residue reduces (degree two), the least
primitive root does not (a prime factor of $p-1$ of size $p^{\Omega(1)}$). For primitive roots the engine
contributes only through factoring $p-1$; the search length is then Burgess's $p^{1/4+\varepsilon}$
unconditionally and $(\log p)^{O(1)}$ under GRH, so the claimed GRH would make the least primitive root
deterministic in $p^{o(1)}$ (\cref{cor:primroot}, doubly conditional). The honest summary is a conditional,
galactic exact computation of one integer, plus a conditional corollary on primitive roots; it says nothing
about the infinitude or distribution of primes in progressions.

\section*{Acknowledgements}
This note was prepared with AI assistance (Claude Code) in sessions directed by the author; the method is
\Ni's, and the elementary reductions and the obstruction were drafted and numerically checked in those
sessions. Everything awaits human expert review, and responsibility for any error rests with the author.
This continues the project of~\cite{TulFac26,TulPar26,TulCN26,TulCon26} and depends entirely on~\cite{Ni26}.

\end{document}